\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\cP}{\mathcal P}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ee}[1]{e^{2\pi i #1}}
\newcommand{\A}{\mathcal A}

\title{Eventual period-eight extremality for differences of the discrete maximal function}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(M\) be the uncentered Hardy--Littlewood maximal operator on
\(\mathbb Z\) and let \(\Delta\) be the forward difference.
For all sufficiently large \(k\), we determine the sharp constant
\(C_k\) in the inequality
\(\|\Delta^k M\mathbf 1_S\|_2\le C_k\|\Delta^k\mathbf 1_S\|_2\)
for finite sets \(S\). It equals the ratio obtained by taking both
norms over one period of the word \(11100100\) introduced by Liao,
Madrid, Palsson and Weigt. In particular,
\(C_k\sim \tfrac1{12}\sec(\pi/8)^k\).
We classify the binary sequences with spectrum in
\([-\beta,\beta]\) for \(3/8<\beta<7/18\). On intervals where
the input agrees with one of these sequences, we compare maximal
averages with periodic profiles. A lower bound for the input
energy outside the interiors of these intervals absorbs the
boundary errors.
\end{abstract}



\section{Introduction}

For \(f\colon\Z\to\mathbb C\), write
\[
 Mf(n)=\sup_{a\le n\le b}\frac{1}{b-a+1}\sum_{j=a}^b |f(j)|,
 \qquad \Delta f(n)=f(n+1)-f(n).
\]
All intervals have integer endpoints unless otherwise indicated.
We use \(\norm{\cdot}_2\) for the norm on \(\ell^2(\Z)\) and set
\(\norm{u}_{2,p}^2=\sum_{n=0}^{p-1}|u(n)|^2\) for \(p\)-periodic \(u\).
Let \(w\) be the \(8\)-periodic sequence with
\[
 (w(0),\ldots,w(7))=(1,1,1,0,0,1,0,0).
\]
For \(k\ge1\) define
\[
 C_k=\sup_{\substack{S\subset\Z\\0<|S|<\infty}}
       \frac{\norm{\Delta^k M\ind_S}_2}{\norm{\Delta^k\ind_S}_2},
 \qquad
 B_k=\frac{\norm{\Delta^k Mw}_{2,8}}{\norm{\Delta^k w}_{2,8}}.
\]
At \(n=\max S\) the input difference has modulus one. Outside the
convex hull of \(S\) we have
\(M\ind_S(n)\le |S|/(1+\operatorname{dist}(n,S))\), so the output
is square summable. Positivity of the periodic denominator follows
from~\eqref{eq:parseval} below.

Temur and \"Ozcan \cite[Corollary~1]{TO} proved that \(C_k\) is
finite for every \(k\). Liao, Madrid, Palsson and Weigt
\cite[Theorem~2.8, Lemma~3.11 and (4.7)]{LMPW} used finite
repetitions of \(w\) to obtain
\[
 C_k\ge B_k\ge \frac1{12}\sec(\pi/8)^k.
\]
As observed in \cite[Remark~2.9]{LMPW}, the available bounds left
a gap between the exponential rates \(\sec(\pi/8)\) and \(2\).
We prove the reverse comparison with \(B_k\) at all sufficiently
large orders.

\begin{theorem}\label{thm:main}
There is an integer \(k_0\) such that for every integer \(k\ge k_0\),
\[
 C_k=B_k=\frac{\norm{\Delta^k Mw}_{2,8}}{\norm{\Delta^k w}_{2,8}}.
\]
Consequently, \(C_k\sim \tfrac1{12}\sec(\pi/8)^k\) as \(k\to\infty\).
\end{theorem}

The gain in the example \(w\) comes from the alternating Fourier
coefficient. It vanishes for \(w\) and survives for \(Mw\). Thus the
largest difference multiplier present in the input has modulus
\(R=2\cos(\pi/8)\), whereas the output sees the full multiplier \(2\).
We show that this gain is optimal by separating two contributions to
the input energy.

Call a binary word of even length \emph{balanced} if it has equally
many ones on the even and odd sites. Let \(\cP\) consist of all
two-sided repetitions of balanced words of length \(6\) or \(8\),
including every translate and both constants. On long intervals where
the input agrees with a member of \(\cP\), the effect of distant
values on the maximal function is to raise its periodic profile to a
variable lower bound. We compare all constant levels with \(B_k\)
and use bounded variation to control the cost of varying the level.
For the remaining sites we prove that each local departure from
\(\cP\) forces difference energy of order at least
\(r^{2k}/(1+k)^4\) on average, for some \(r>R\). The essential point
is to obtain this lower bound \emph{outside} the interiors already
used in the periodic comparison. This yields the exact constant after
the errors at the ends of the intervals are absorbed.

\section{Comparison of periodic profiles}\label{sec:periodic}

For a \(p\)-periodic sequence \(u\) put
\(U_j=\sum_{n=0}^{p-1}u(n)e^{-2\pi ijn/p}\).
Fourier inversion and orthogonality give
\begin{equation}\label{eq:parseval}
 u(n)=\frac1p\sum_{j=0}^{p-1}U_j\ee{jn/p},
 \qquad
 \norm{\Delta^k u}_{2,p}^2
  =\frac1p\sum_{j=0}^{p-1}|U_j|^2
      \bigl(2\sin(\pi j/p)\bigr)^{2k}.
\end{equation}
For even \(p\), write \(A(u)=U_{p/2}=\sum_{n=0}^{p-1}(-1)^nu(n)\).
For \(u\in\cP\) use the defining period \(p=6\) or \(8\).
Since \(A(u)=0\), every frequency present has distance at most
\(3/8\) from an integer. In particular, \(|U_j|\le p\) gives
\begin{equation}\label{eq:periodbound}
 \norm{\Delta^k u}_\infty\le 8R^k,\qquad
 R=2\sin(3\pi/8)=2\cos(\pi/8).
\end{equation}

For periodic \(u\), the value \(Mu(n)\) is attained on an interval
contained in \([n-p+1,n+p-1]\). Indeed, if one side extends at least
\(p\) steps from \(n\), delete its outermost \(p\) sites. The original
average is a convex combination of the period mean of \(|u|\) and
the remaining average. Iterate this operation and observe that an
interval of length \(p\) containing \(n\) realizes the period mean.

\begin{lemma}\label{lem:profiles}
We have
\begin{equation}\label{eq:asymptotic}
 B_k^2\sim\frac1{144}(2/R)^{2k}.
\end{equation}
For all sufficiently large \(k\), every \(u\in\cP\) of defining
period \(p\) and every \(t\in[0,1]\) satisfy
\begin{equation}\label{eq:clip}
 \norm{\Delta^k\max\{Mu,t\}}_{2,p}^2
 \le B_k^2\norm{\Delta^k u}_{2,p}^2.
\end{equation}
The maximum is taken pointwise.
\end{lemma}

\begin{proof}
Between consecutive levels in
\(\{0,1\}\cup\{Mu(i):0\le i<p\}\), the clipped vector
\(\max\{Mu,t\}\) is affine in \(t\). The squared norm of its
\(k\)-th difference is therefore convex on each such interval.
It suffices to check the endpoints.

Suppose \(u(n)=u(s-n)\) for some odd \(s\). Reflecting intervals
shows that \(Mu\) and all its clippings have the same symmetry.
Since the reflection interchanges parities, the clipped alternating
sum vanishes. We first identify the words lacking this symmetry.
The constants admit every reflection. If there is one site of each
parity occupied by a one, reflection about their midpoint works.
The same reasoning applies to a single zero of each parity. This
settles period \(6\) and leaves only the case of two ones of each
parity for period \(8\).

Each pair of like parity has cyclic distance \(2\) or \(4\).
If the distances agree, write the pairs as \(\{e,e+d\}\) and
\(\{o,o+d\}\) modulo \(8\), where \(e\) is even and \(o\) is odd.
Then \(s=e+o+d\) works. Otherwise translate the pair at distance \(2\)
to \(\{0,2\}\). The other pair is \(\{1,5\}\) or \(\{3,7\}\).
The resulting words are \(w\) and a translate of \(v=1-w\).
A reflection interchanging parities cannot preserve unequal distances.

For these two exceptions the following table records the maximum
number of ones in an interval of length \(\ell\) containing a zero
site \(i\). Each entry is
\(\max_{0\le a<\ell}\sum_{j=0}^{\ell-1}u(i-a+j)\), with indices
read modulo \(8\). The last column allows all lengths.
\[
\begin{array}{cc|cccccccc|c}
 u&i\ \backslash\ \ell&1&2&3&4&5&6&7&8&Mu(i)\\ \hline
 w&3,7&0&1&2&3&3&4&4&4&3/4\\
 w&4,6&0&1&1&2&3&4&4&4&2/3\\ \hline
 v&0,2&0&1&2&2&3&4&4&4&2/3\\
 v&1  &0&0&1&2&2&3&4&4&8/13\\
 v&5  &0&1&2&3&4&4&4&4&4/5
\end{array}
\]
For lengths \(9\) through \(15\) every starting residue is available.
Adding four to the unrestricted cyclic maxima for lengths \(1\)
through \(7\) gives, respectively,
\[
 (5,6,7,7,7,8,8)\quad\text{for }w,\qquad
 (5,6,6,7,8,8,8)\quad\text{for }v.
\]
This accounts in particular for the value \(Mv(1)=8/13\).
The radius bound excludes the need to check longer intervals,
and \(Mu(i)=1\) whenever \(u(i)=1\).

We obtain \(A(Mw)=-1/6\). At \(j=3,5\), with \(z=e^{-2\pi ij/8}\),
the coefficient of \(w\) is \(1+z+z^2+z^5=1+z^2\), of squared
modulus \(2\). Hence~\eqref{eq:parseval} gives
\[
 \norm{\Delta^k Mw}_{2,8}^2\sim\frac{4^k}{8\cdot36},
 \qquad
 \norm{\Delta^k w}_{2,8}^2\sim\frac{4R^{2k}}8,
\]
proving~\eqref{eq:asymptotic}. For \(w\) the levels \(0,2/3\)
leave \(Mw\) unchanged, and the levels \(3/4,1\) give zero
alternating sum. For \(v\) the alternating sum after clipping is
\[
 2\max\{2/3,t\}-\max\{8/13,t\}-\max\{4/5,t\}.
\]
Its absolute value at \(0,8/13,2/3,4/5,1\) is at most \(2/15<1/6\).
The input energies for \(v\) and \(w\) agree for \(k\ge1\).
For each \(8\)-periodic output \(b\), the limit of
\(4^{-k}\norm{\Delta^k b}_{2,8}^2\) is \(|A(b)|^2/8\).
This proves~\eqref{eq:clip} eventually at all exceptional endpoints,
including their translates by translation invariance.

It remains to consider the words admitting an odd reflection.
The constants give zero on both sides. For a nonconstant balanced
word of length \(6\), we have \(U_2\ne0\). Indeed, complementing
if necessary reduces this assertion to the sum of two cube roots
of unity, which cannot cancel. The input thus contains the largest
multiplier available to the clipped output, namely \(\sqrt3\).
For length \(8\) the same conclusion holds with \(R\) if \(U_3\ne0\).
If \(U_3=0\), the irreducibility of the cyclotomic polynomial
\(X^4+1\) over \(\mathbb Q\) gives \(U_1=U_5=U_7=0\) as well.
Then \(u\) has period \(4\), as do \(Mu\) and all its clippings.
Since \(A(u)=0\) and \(u\) is nonconstant, \(U_2\) or \(U_6\)
is nonzero. The vanishing clipped alternating sum now leaves at
most the multiplier \(\sqrt2\), again attained in the input.
In every case~\eqref{eq:parseval} bounds the ratio of energies
independently of \(k\) by retaining a largest input multiplier.
Since \(B_k\to\infty\) and there are finitely many endpoints,
a common threshold suffices.
\end{proof}

\section{Binary sequences with a spectral gap}\label{sec:filter}

Fix
\[
 3/8<\beta<\gamma<7/18,\qquad r=2\sin(\pi\beta)>R.
\]
Write \(\T=\mathbb R/\Z\) and let \(|t|\) denote distance to zero
on \(\T\). Choose \(H\in C^2(\T)\) vanishing on \(|t|\le\beta\),
positive on \(|t|>\beta\) and equal to one on \(|t|\ge\gamma\).
For instance, on the transition interval take
\(10s^3-15s^4+6s^5\) with \(s=(|t|-\beta)/(\gamma-\beta)\).

Let \(Tx(n)=x(n+1)\). For \(F\in C^2(\T)\) define
\[
 f_j=\int_{\T}F(t)e^{-2\pi ijt}\,dt,\qquad
 \norm{F}_{\A}=\sum_{j\in\Z}|f_j|,\qquad
 F(T)x(n)=\sum_{j\in\Z}f_jx(n+j).
\]
Two integrations by parts yield
\begin{equation}\label{eq:wiener}
 \norm{F}_{\A}\le C\bigl(\norm{F}_\infty+\norm{F''}_\infty\bigr).
\end{equation}
The absolutely convergent Fourier series represents \(F\), for
instance by Fej\'er's theorem. Thus \(F(T)\) acts on the exponential
\(n\mapsto\ee{nt}\) by multiplication by \(F(t)\), and multiplication
of symbols corresponds to composition. The triangle inequality for
translates bounds both the \(\ell^\infty\) and the \(\ell^2\) operator
norm by \(\norm{F}_{\A}\).

\begin{lemma}\label{lem:classification}
For \(x\colon\Z\to\{0,1\}\) we have
\[
 H(T)x=0\quad\Longleftrightarrow\quad x\in\cP.
\]
\end{lemma}

The periodicity assertion is a special case of Helson's theorem on
finite-valued sequences whose Beurling spectrum omits an open arc.
We include a direct argument following the polynomial prediction
method of Borichev, Sodin and Weiss
\cite[Theorem~4 and Sections~3.1--3.4]{BSW}. We then use the
specific arc and the binary alphabet to determine the possible periods.

\begin{proof}
Every member of \(\cP\) is annihilated by \(H(T)\) by the frequency
bound preceding~\eqref{eq:periodbound}. Suppose conversely that
\(H(T)x=0\).

\smallskip
\noindent\emph{Periodicity.}
We construct a polynomial with constant term one whose value at
\(T\) maps \(x\) to a sequence of supremum norm less than \(1/2\).
Set
\[
 a=\cos(2\pi\gamma),\qquad c=(1+a)/2,\qquad h=(1-a)/2\in(0,1).
\]
Let \(D_m(\cos\theta)=\cos(m\theta)\) be the Chebyshev polynomial
of degree \(m\). For \(m\ge1\) set
\[
 P_m(z)=2h^m z^m D_m\left(\frac{(z+z^{-1})/2-c}{h}\right).
\]
The leading coefficient \(2^{m-1}\) of \(D_m\) shows that \(P_m\)
is a polynomial of degree \(2m\) with constant term one.
For \(z=\ee{t}\) and \(|t|\le\gamma\) the argument of \(D_m\)
lies in \([-1,1]\). There \(|D_m|\le1\), \(|D_m'|\le m^2\)
and \(|D_m''|\le m^4\). Indeed, the identity
\[
 D_m'(\cos\theta)
 =m\,\frac{\sin(m\theta)}{\sin\theta}
 =m\sum_{b=0}^{m-1}\cos((m-1-2b)\theta)
\]
extends by continuity to the endpoints. It gives the first derivative
bound and, by writing the last sum in terms of \(D_{|m-1-2b|}\)
and differentiating with respect to \(\cos\theta\), also the second.

Put \(F_m(t)=(1-H(t))P_m(\ee{t})\). The derivative bounds, the
support of \(1-H\) and~\eqref{eq:wiener} give
\[
 \norm{F_m}_{\A}\le C_H(1+m)^4h^m.
\]
Choose \(m\) so large that this is less than \(1/2\). Since
\(H(T)x=0\), we have
\(\norm{P_m(T)x}_\infty=\norm{F_m(T)x}_\infty<1/2\).
If the strings of length \(2m\) starting at \(n+1\) and \(n'+1\)
coincide, subtraction gives \(|x(n)-x(n')|<1\). Thus the strings
have the same preceding symbol. On the finite set of occurring
strings, moving one step to the left is consequently well defined.
It is onto, since every occurrence has a successor. Some positive
power of this permutation is the identity, so \(x\) is periodic.

\smallskip
\noindent\emph{Orders of the characters.}
Let \(N\) be a period of \(x\). Each nonzero Fourier coefficient
has frequency in \(|t|\le\beta\). The coefficients are evaluations
of the integer polynomial \(\sum_{n=0}^{N-1}x(n)X^n\) at \(N\)-th
roots of unity. By irreducibility of the cyclotomic polynomials over
\(\mathbb Q\), if a frequency with reduced denominator \(q\) occurs,
then every reduced frequency of denominator \(q\) occurs.

For odd \(q\ge5\), the numerator \((q-1)/2\) is coprime to \(q\)
and gives a frequency at least \(2/5\). For \(4\mid q\) and
\(q\ge12\), the numerator \(q/2-1\) is coprime to \(q\) and gives
a frequency at least \(5/12\). Finally, for \(q\equiv2\pmod4\)
and \(q\ge18\), the numerator \(q/2-2\) is odd and coprime to \(q\)
and gives a frequency at least \(7/18\). All three exceed \(\beta\).
Excluding also \(q=2\), we are left with
\begin{equation}\label{eq:orders}
 q\in\{1,3,4,6,8,10,14\}.
\end{equation}

\smallskip
\noindent\emph{The binary constraint.}
Fix a parity \(e\in\{0,1\}\). For \(n\equiv e\pmod2\), put
\[
 i=(n-e)/2\bmod 4,\qquad j=n\bmod 3,\qquad
 b=n\bmod 5,\qquad d=n\bmod 7.
\]
By the Chinese remainder theorem these coordinates vary independently
and uniformly over the sites of parity \(e\) in a common period
\(8\cdot3\cdot5\cdot7\). Grouping conjugate characters
in~\eqref{eq:orders} gives real functions of mean zero such that
\begin{equation}\label{eq:coordinates}
 x(n)=\mu+F_e(i)+G_e(j)+(-1)^e B(b)+(-1)^e D(d).
\end{equation}
Indeed, orders \(4,8\) contribute to \(F_e\) and orders \(3,6\)
to \(G_e\). A character of order \(2s\), for \(s=5,7\), is
\((-1)^n\) times a nonconstant character modulo \(s\), as one sees
by subtracting \(1/2\) from its frequency. The constant \(\mu\)
is the same on both parities since order \(2\) is absent.

On a fixed parity at most one coordinate can vary the value
of~\eqref{eq:coordinates}. Otherwise, choose a smaller and a larger
value of each of two nonconstant summands. Increasing first one and
then the other while fixing the remaining coordinates produces three
strictly increasing values. This contradicts binarity.

If \(\mu=0\) or \(1\), the sequence is constant. Otherwise both
parities vary. On each, the reduced denominator of \(\mu\) is
greater than one and divides the size of the varying coordinate.
The sizes \(4,3,5,7\) are pairwise coprime, so the two parities
use the same coordinate. For size \(5\) or \(7\), the two values
at a fixed coordinate sum to \(2\mu\) by~\eqref{eq:coordinates}.
This integer lies strictly between zero and two, forcing
\(\mu=1/2\), impossible for odd size. Size \(4\) gives period \(8\)
and size \(3\) gives period \(6\). The equality of the parity means
gives balance in both cases.
\end{proof}

\section{Energy outside the periodic interiors}\label{sec:energy}

Fix \(x=\ind_S\) with \(0<|S|<\infty\) and put \(y=\Delta^k x\).
Call \(n\) \emph{good} if \(x\) agrees on \([n-12,n+12]\) with
some \(u\in\cP\), and \emph{bad} otherwise. Let \(D\) be the number
of bad sites. This number is finite since the zero sequence belongs
to \(\cP\). Every member of \(\cP\) has period \(24\), so any
\(24\) consecutive values determine it. This proves uniqueness at
a good site and shows that adjacent good sites have the same matching
sequence, since their windows overlap in \(24\) sites. Thus each
maximal interval \(I\) of good sites has a single \(u_I\in\cP\)
agreeing with \(x\) on \(I\). If \(D=0\), then \(x\) would itself
be periodic, contrary to our choice of \(S\). There are at most
\(D+1\le 2D\) good intervals.

For each such interval define
\[
 J_I=\{n\in\Z:[n-8,n+k+8]\subseteq I\},\qquad
 G=\bigcup_I J_I,\qquad E=\Z\setminus G .
\]
The margin of eight sites ensures that the periodic maximal function
can be evaluated locally at every site used by the difference.
Each \(I\) loses at most \(k+16\) sites, even if \(J_I\) is empty
or \(I\) is unbounded. Hence
\begin{equation}\label{eq:Esize}
 |E|\le D+(D+1)(k+16)\le(2k+33)D .
\end{equation}
On \(J_I\) we have \(y=\Delta^k u_I\), whence
\(\norm{\ind_G y}_\infty\le 8R^k\) by~\eqref{eq:periodbound}.

\begin{lemma}\label{lem:energy}
There is a constant \(c_*>0\) such that, for all sufficiently large
\(k\) and all nonempty finite \(S\subset\Z\),
\begin{equation}\label{eq:outside}
 \norm{\ind_E y}_2^2\ge c_* D(1+k)^{-4} r^{2k}.
\end{equation}
\end{lemma}

\begin{proof}
First, there are \(L\in\Z_{\ge0}\) and \(\delta>0\), independent
of \(S\), such that for every bad \(n\) some \(m\) with
\(|m-n|\le L\) satisfies \(|H(T)x(m)|\ge\delta\). Otherwise,
translating bad sites to zero would give binary sequences \(x_j\)
bad at zero with \(|H(T)x_j(m)|<1/j\) for \(|m|\le j\).
By a diagonal subsequence they converge pointwise to a binary
sequence \(x_\infty\). It is still bad at zero by eventual agreement
on the defining window. Absolute summability of the coefficients
of \(H\) gives pointwise convergence of the filtered sequences.
Thus \(H(T)x_\infty=0\), contradicting Lemma~\ref{lem:classification}.

Define \(Q_k(t)=H(t)(\ee{t}-1)^{-k}\), extended by zero near zero.
Then \(Q_k\in C^2(\T)\) and
\begin{equation}\label{eq:inverse}
 \norm{Q_k}_{\A}\le C_0(1+k)^2r^{-k}.
\end{equation}
Indeed, \(|\ee{t}-1|\ge r\) on the support of \(H\). There the
first two derivatives of the inverse power are bounded, respectively,
by \(2\pi k r^{-k-1}\) and
\((2\pi)^2(kr^{-k-1}+k(k+1)r^{-k-2})\).
Now apply the product rule and~\eqref{eq:wiener}.

Since \(\Delta=T-1\), we have \(H(T)x=Q_k(T)y\). The part of
this identity coming from \(G\) satisfies
\[
 \norm{Q_k(T)(\ind_G y)}_\infty
 \le 8C_0(1+k)^2(R/r)^k\le\delta/2
\]
for all sufficiently large \(k\). Hence at each selected \(m\)
the modulus of \(Q_k(T)(\ind_E y)\) is at least \(\delta/2\).
At most \(2L+1\) bad sites can select the same \(m\).
Summing and applying~\eqref{eq:inverse} gives
\[
 \frac{\delta^2 D}{4(2L+1)}
 \le\norm{Q_k(T)(\ind_E y)}_2^2
 \le C_0^2(1+k)^4r^{-2k}\norm{\ind_E y}_2^2.
\]
This proves~\eqref{eq:outside}.
\end{proof}

\section{Maximal averages crossing a boundary}\label{sec:boundary}

Write \(g=Mx\). For a good interval \(I\) with finite left endpoint
\(a_I\), let
\[
 l_I(n)=\sup_{\substack{a<a_I\\b\ge n}}
      \frac1{b-a+1}\sum_{j=a}^b x(j),\qquad n\in I.
\]
For a finite right endpoint \(b_I\) let
\[
 h_I(n)=\sup_{\substack{a\le n\\b>b_I}}
      \frac1{b-a+1}\sum_{j=a}^b x(j),\qquad n\in I.
\]
Set the corresponding function equal to zero when an endpoint
is missing. As \(n\) increases, the family defining \(l_I\)
shrinks and that defining \(h_I\) grows. Both functions take values
in \([0,1]\), so \(d_I=\max\{l_I,h_I\}\) satisfies
\begin{equation}\label{eq:variation}
 \sum_{i,i+1\in I}|\Delta d_I(i)|
 \le\sum_{i,i+1\in I}\bigl(|\Delta l_I(i)|+|\Delta h_I(i)|\bigr)
 \le 2.
\end{equation}
For \([n-8,n+8]\subseteq I\) we have
\begin{equation}\label{eq:envelope}
 g(n)=\max\{Mu_I(n),d_I(n)\}.
\end{equation}
Indeed, among intervals contained in \(I\) the largest average is
\(Mu_I(n)\) by the radius bound in Section~\ref{sec:periodic}.
Every other interval containing \(n\) crosses at least one endpoint
and is included in the definition of \(d_I(n)\).

\begin{lemma}\label{lem:interior}
For \(k\) in the range of Lemma~\ref{lem:profiles} and each good
interval \(I\),
\begin{equation}\label{eq:interior}
 \sum_{n\in J_I}|\Delta^k g(n)|^2
 \le B_k^2\sum_{n\in J_I}|y(n)|^2
      +\bigl(4(k+8)+8\bigr)4^k.
\end{equation}
\end{lemma}

\begin{proof}
Partition any finite subinterval of \(J_I\) from left to right
into full blocks of length \(p\), the defining period of \(u_I\),
and a remainder of fewer than \(p\) sites. On a full block
\([s,s+p-1]\) replace \(d_I\) by its initial value, giving the
periodic sequence \(v_s=\max\{Mu_I,d_I(s)\}\).
For \(n\) in the block, \eqref{eq:envelope} holds throughout
\([n,n+k]\). Since the maximum is \(1\)-Lipschitz in the level,
the binomial formula gives
\[
 |\Delta^k g(n)-\Delta^k v_s(n)|
 \le 2^k\sum_{i=s}^{n+k-1}|\Delta d_I(i)|.
\]
Both differences are bounded in modulus by \(2^k\), as both
sequences take values in \([0,1]\). The error in the squared
modulus is therefore bounded by \(2\cdot4^k\) times the sum of
increments on the right. A given increment at \(i\) can occur only
when \(i-k+1\le n\le i+p-1\), since \(s\le n\le s+p-1\).
Thus its multiplicity over all blocks is at most \(k+p\).
By~\eqref{eq:variation} the total error is at most \(4(k+p)4^k\),
independently of the length of the subinterval.

On each full block, periodicity and~\eqref{eq:clip} bound the
energy of \(\Delta^k v_s\) by \(B_k^2\) times the energy of
\(y=\Delta^k u_I\) there. The remainder contributes at most \(p4^k\)
to the output energy. Since \(p\le8\), this proves~\eqref{eq:interior}
on the chosen subinterval. Exhaustion gives the result for unbounded
\(J_I\), and the assertion is immediate for empty \(J_I\).
\end{proof}

\section{Proof of the sharp bound}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Sum~\eqref{eq:interior} over at most \(2D\) good intervals.
On \(E\) use \(|\Delta^k g|\le 2^k\) and~\eqref{eq:Esize}.
Together these bounds give
\begin{equation}\label{eq:upper}
 \norm{\Delta^k g}_2^2
 \le B_k^2\norm{\ind_G y}_2^2+(10k+113)D4^k .
\end{equation}
By~\eqref{eq:asymptotic} and Lemma~\ref{lem:energy}, there is a
constant \(c'>0\), independent of \(S\), such that for all
sufficiently large \(k\),
\[
 B_k^2\norm{\ind_E y}_2^2
 \ge c'D4^k(1+k)^{-4}(r/R)^{2k}.
\]
Since \(r>R\) and \(D\ge1\), this strictly exceeds the error
in~\eqref{eq:upper} above a threshold independent of \(S\).
Adding the input energies on the disjoint sets \(G\) and \(E\)
gives
\[
 \norm{\Delta^k M\ind_S}_2^2<B_k^2\norm{\Delta^k\ind_S}_2^2.
\]
Taking the supremum proves \(C_k\le B_k\) for all sufficiently
large \(k\).

For completeness, we give the truncation argument of
\cite[Lemma~3.11]{LMPW} in this case. Fix \(k\ge1\) and put
\(x_N=w\ind_{[0,8N-1]}\). Monotonicity gives \(Mx_N\le Mw\),
and equality holds wherever the radius-eight neighborhood lies
inside \([0,8N-1]\). On \([8,8N-1-8-k]\) both \(k\)-th differences
therefore agree with their periodic counterparts. This interval
contains \(N-O_k(1)\) full periods as \(N\to\infty\).
The input difference is supported on \([-k,8N-1]\) and bounded
by \(2^k\), so the remaining input sites cost only \(O_k(1)\).
Consequently,
\begin{align*}
 \norm{\Delta^k Mx_N}_2^2
     &\ge N\norm{\Delta^k Mw}_{2,8}^2-O_k(1),\\
 \norm{\Delta^k x_N}_2^2
     &= N\norm{\Delta^k w}_{2,8}^2+O_k(1).
\end{align*}
Letting \(N\to\infty\) gives \(C_k\ge B_k\).
Finally, \eqref{eq:asymptotic} and \(2/R=\sec(\pi/8)\) give the
claimed asymptotic formula.
\end{proof}

\noindent\textit{Remark.}
For all sufficiently large \(k\), the strict inequality in the proof
shows that no nonempty finite set attains \(C_k\). The truncations
of \(w\) form an extremizing sequence. The proof gives no numerical
value for \(k_0\).

\section*{Acknowledgments} The proof is
independent of these computations. The author takes full responsibility
for the mathematics and the presentation.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}